\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{184D63}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={The transverse matrix element of the odd XXZ ring at Delta = -1/2 and the amplitude of its spin correlations},pdfauthor={Yan Ru Pei},pdfkeywords={XXZ spin chain, Razumov-Stroganov conjectures, quantum Knizhnik-Zamolodchikov equation, Schur functions, correlation amplitudes, six-vertex model}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\dd}{\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rev}{\operatorname{rev}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\up}{\uparrow}
\newcommand{\dn}{\downarrow}
\newcommand{\cR}{\check R}
\newcommand{\cN}{\mathcal N}
\newcommand{\cX}{\mathcal X}
\newcommand{\cE}{\mathcal E}

\newcommand{\release}{\quad\textperiodcentered\quad{\normalsize\href{https://doi.org/10.5281/zenodo.25534883}{10.5281/zenodo.25534883}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\title{\bfseries The transverse matrix element of the odd XXZ ring\\at \(\Delta=-1/2\) and the amplitude of its spin correlations}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 2026\release}
\begin{document}
\maketitle
\begin{abstract}
On a periodic ring of odd length \(N=2n+1\) the XXZ spin chain at \(\Delta=-1/2\) has a pair of ground states, with \(S^z=\pm1/2\). Razumov and Stroganov conjectured that the matrix element of \(\sigma^x\) at one site between them equals \(\frac1{2n+1}\prod_{k=1}^n\frac{3k+1}{3k-1}\). We prove this. The matrix element is the homogeneous value of a ratio of Schur functions. For the polynomial solution of the quantum Knizhnik--Zamolodchikov equations found by Razumov, Stroganov and Zinn-Justin, the norm is known to factorize in the presence of all inhomogeneities. We show that the overlap of the two spin sectors factorizes as well, with the variable of the flipped site doubled in one factor and absent from the other. The matrix element decays as \(\kappa N^{-1/3}\) with \(\kappa=2^{-2/3}\Gamma(2/3)/\Gamma(4/3)\). The number \(\kappa^2(2\pi)^{-2/3}\) is exactly the amplitude \(A\) in \(\langle\sigma^+_0\sigma^-_r\rangle\sim A\,r^{-2/3}\) that Lukyanov, Zamolodchikov and Terras predicted from the sine-Gordon field theory, and at this anisotropy their integral has the closed form \(A=9\,\Gamma(2/3)^2/(4\pi^{2/3}\Gamma(1/3)^2)\). We also show how the two facts are linked. Suppose that on tori of even width the six-vertex partition function and the pairs of arrow defects have their expected compact-boson limits, with defects measured in units of the matrix element on the even ring. Then odd and even rings have asymptotically the same matrix element, so that the odd ring fixes the normalization. With a bound on two pairs and a uniformity assumption for long rings, the infinite chain has the amplitude \(A\).
\end{abstract}

\section{Introduction}\label{intro}

Consider the periodic spin-\(\frac12\) chain
\begin{equation}\label{H}
 H=-\frac12\sum_{j=1}^N\bigl(\sigma^x_j\sigma^x_{j+1}+\sigma^y_j\sigma^y_{j+1}+\Delta\,\sigma^z_j\sigma^z_{j+1}\bigr),\qquad \Delta=-\tfrac12,
\end{equation}
on a ring of odd length \(N=2n+1\). Its lowest energy is exactly \(-3N/4\) and is attained in the two sectors \(S^z=\pm\frac12\). Razumov and Stroganov \cite{RS} observed that the ground states are extraordinary. If the smallest component is set to one, all components are integers, the largest is the number of alternating sign matrices, and several correlations at finite \(N\) are products of small factors. They stated seven conjectures, based on exact data up to \(N=17\). The last one concerns both ground states at once. A weak transverse field splits them, and to first order the splitting is given by the matrix element of \(\sigma^x_j\).

We write \(v_+,v_-\) for the unit ground states with \(S^z=\frac12,-\frac12\) and positive components, and \(\sigma^\pm=\frac12(\sigma^x\pm\ii\sigma^y)\).

\begin{theorem}\label{hom}
For every \(n\ge0\) and every site \(j\),
\begin{equation}\label{main}
 \langle v_+,\sigma^x_jv_-\rangle=\langle v_+,\sigma^+_jv_-\rangle=\frac1{2n+1}\prod_{k=1}^n\frac{3k+1}{3k-1}
 =\frac{\Gamma(2/3)}{\Gamma(4/3)}\,\frac{\Gamma(n+4/3)}{(2n+1)\,\Gamma(n+2/3)} .
\end{equation}
In particular it equals \(\kappa N^{-1/3}(1+o(1))\) as \(N\to\infty\), with \(\kappa=2^{-2/3}\Gamma(2/3)/\Gamma(4/3)=0.95527\ldots\)
\end{theorem}

This is Conjecture 7 of \cite{RS}. With the numbers \(A_n=1,2,7,42,\dots\) of alternating sign matrices of order \(n\), and the numbers \(A_{\rm HT}(2n+1)=1,3,25,588,\dots\) of those of odd order \(2n+1\) that are invariant under a half-turn, the right side is also
\begin{equation}\label{ht}
 \frac{A_nA_{n+1}}{A_{\rm HT}(2n+1)} .
\end{equation}
Several other conjectures of \cite{RS} have been proved. Razumov, Stroganov and Zinn-Justin showed that the components are integers and that the one observed to be the largest equals \(A_n\) \cite{RSZ}. Di Francesco, Zinn-Justin and Zuber obtained the sum of the components and the norm \cite{DZZ}, and Cantini the emptiness formation probabilities \cite{Can}. These quantities involve one ground state at a time. The present one connects the two spin sectors. It has also been met from other directions. In the supersymmetric \(XYZ\) chain it is the magnetization per site at the critical point, and Fendley and Hagendorf fitted \(0.95527\,L^{-1/3}\) to it \cite{FH}, which is the asymptotic law of Theorem~\ref{hom}. It is also the order parameter of a number-parity effect in chains with ferromagnetic exchange in the plane \cite{CBMR}.

\paragraph{With inhomogeneities.} The proof gives more than the number. Razumov, Stroganov and Zinn-Justin \cite{RSZ} constructed a vector \(\Psi(z_1,\dots,z_N)\) with polynomial entries that solves the quantum Knizhnik--Zamolodchikov equations at \(q=\ee^{2\pi\ii/3}\) and reduces to the ground state when all \(z_j\) are equal. Let
\begin{equation}\label{schur}
 s_m(x_1,\dots,x_m)=\frac{\det(x_i^{E_j})_{i,j\le m}}{\det(x_i^{j-1})_{i,j\le m}},\qquad
 s^*_m(x_1,\dots,x_m)=\frac{\det(x_i^{E^*_j})_{i,j\le m}}{\det(x_i^{j-1})_{i,j\le m}},
\end{equation}
where \(E=(0,1,3,4,6,7,\dots)\) lists the nonnegative integers not congruent to \(2\) modulo \(3\) and \(E^*=(0,2,3,5,6,8,\dots)\) those not congruent to \(1\). These are Schur functions, with \(s_0=1\). For \(m=2n\) the partition of \(s_m\) is \((n-1,n-1,\dots,1,1,0,0)\). For \(m=2n+1\) the partitions of \(s_m\) and \(s^*_m\) are \((n,n-1,n-1,\dots,0,0)\) and \((n,n,\dots,1,1,0)\). A bilinear form in \(\Psi\) that reduces to the norm is a multiple of \(s_N(z)s^*_N(z)\), by a formula of Cantini \cite[(69)]{Can}. A related inhomogeneous norm formula is in \cite[(4.18)]{DZZ}. Theorem~\ref{inh} in Section~\ref{qkz} says that the form that reduces to the matrix element of \(\sigma^\pm_1\) is
\[
 (-1)^n\,s_{N-1}(z_2,\dots,z_N)\,s_{N+1}(z_1,z_1,z_2,\dots,z_N).
\]
The variable at the site of the flipped spin appears twice in one factor and not at all in the other. Ikhlef and Ponsaing found the same structure, with symplectic characters in place of Schur functions, for the probability that a percolation hull on a strip passes the first site \cite[(4.5)]{IP}. We use the same kind of induction as these authors: symmetry, a bound on the degree, and recursion at \(z_i=q^{\pm2}z_j\). The norm comes out of the same argument, so we prove both formulas. At equal parameters \eqref{main} becomes a quotient of dimensions of representations of general linear groups.

\paragraph{The amplitude.} The exponent \(\frac13\) in Theorem~\ref{hom} is half the exponent of the transverse correlation of the infinite chain, which at large distance is expected to behave as
\begin{equation}\label{LL}
 \langle\sigma^+_0\sigma^-_r\rangle\sim\frac{A}{r^{\eta}},\qquad \Delta=\cos\pi\eta .
\end{equation}
The exponent goes back to Luther and Peschel \cite{LP}. The amplitude is a much later prediction: Lukyanov and Zamolodchikov \cite{LZ} derived it from a conjecture for exact expectation values in the sine-Gordon model (see also \cite{Luk}), and Lukyanov and Terras \cite{LT} rederived and extended it. Hikihara and Furusaki confirmed the value numerically \cite{HF}, also at the point of interest here. In the normalization of \cite[(2.47), (4.1)]{LT} it reads
\begin{equation}\label{LT}
 2A(\eta)=\frac1{2(1-\eta)^2}\left[\frac{\Gamma\bigl(\frac\eta{2-2\eta}\bigr)}{2\sqrt\pi\,\Gamma\bigl(\frac1{2-2\eta}\bigr)}\right]^{\eta}
 \exp\left\{-\int_0^\infty\frac{\dd t}t\left(\frac{\sinh\eta t}{\sinh t\,\cosh(1-\eta)t}-\eta\,\ee^{-2t}\right)\right\}.
\end{equation}
The point \(\Delta=-\frac12\) corresponds to \(\eta=\frac23\).

\begin{proposition}\label{closed}
At \(\eta=\frac23\) the amplitude \eqref{LT} is
\begin{equation}\label{A}
 A=\frac{9\,\Gamma(2/3)^2}{4\,\pi^{2/3}\,\Gamma(1/3)^2}=0.26800\ldots=\frac{\kappa^2}{(2\pi)^{2/3}} .
\end{equation}
\end{proposition}

The second equality is what conformal field theory leads one to expect. On a ring of length \(N\) the correlation should be \(F^2\,(2\sin\frac{\pi r}N)^{-\eta}\), where \(F\) is the matrix element of \(\sigma^+\) between neighbouring lowest states. If \(F\simeq\kappa N^{-1/3}\), letting \(r/N\to0\) gives \(\kappa^2(2\pi)^{-2/3}\). That a local operator has the same leading normalization on odd and even rings is part of the field-theory argument in \cite[\S2]{LT}. So Theorem~\ref{hom} determines the amplitude by a route that does not pass through the sine-Gordon model or its conjectured expectation values, and the two answers agree exactly.

We do not know of a proof of the prediction for \(A\) away from the free-fermion point \(\Delta=0\). For \(-1\le\Delta\le\frac12\), Ryan \cite{Ryan} proves power-law upper and lower bounds on the transverse correlation.

In Section~\ref{torus} we make the above derivation precise, and in a form suited to what is being proved about the model. Rigorous results on the six-vertex model, which shares its eigenvectors with \eqref{H}, concern lattices of even width \cite{DKLM,AD}, where the height function has a consistent parity. The formula \eqref{main} lives on odd rings. We formulate hypotheses (S1)--(S4) that describe the compact-boson limit on tori of \emph{even} width. Defects are measured in units of the matrix element on the even ring, whose size is left open. In physical terms the hypotheses say that the model is in the expected universality class and that a defect has the same strength on tori of even and of odd height. They say nothing about the size of the amplitudes. We do not prove them here.

\begin{theorem}\label{cond}
Fix \(1\le c\le2\), let \(\Delta=1-c^2/2=\cos\pi\eta\), and let \(F_L\) be the matrix element of \(\sigma^+_1\) between the positive lowest states of \eqref{H} with \(S^z=0,1\) for even \(L\), and with \(S^z=-\frac12,\frac12\) for odd \(L\). The hypotheses {\rm(S1)--(S4)} are those of Section~\ref{hyp}.
\begin{enumerate}
\item[(i)] Under {\rm(S1)--(S3)}, \(F_L/F_{L+1}\to1\) as \(L\to\infty\). If \(r/N\to u\in(0,1)\) with \(N\) even, the correlation in the lowest state with \(S^z=0\) satisfies \(F_N^{-2}\langle\sigma^+_0\sigma^-_r\rangle_N\to(2\sin\pi u)^{-\eta}\).
\item[(ii)] At \(c=\sqrt3\), \(\Delta=-\frac12\), under {\rm(S1)--(S3)},
\[
 N^{1/3}F_N\to\kappa,\qquad N^{2/3}\langle\sigma^+_0\sigma^-_r\rangle_N\to A\left(\frac{\pi}{\sin\pi u}\right)^{2/3}.
\]
Under {\rm(S1)--(S4)} the correlation \(\langle\sigma^+_0\sigma^-_r\rangle_\infty\) of the infinite chain satisfies \(r^{2/3}\langle\sigma^+_0\sigma^-_r\rangle_\infty\to A\), with \(A\) from \eqref{A}.
\end{enumerate}
\end{theorem}

The content of part (i) is the passage between parities. An odd ring carries half-integer flux, has a doubly degenerate top eigenvalue, and as a torus of even width and odd height it shows alternating signs in the electric sectors. The proof compares the same torus read in its two directions, and the degeneracy itself identifies the two states.

\paragraph{Organization.} Section~\ref{qkz} introduces \(\Psi\) and states the factorization. Sections~\ref{deg} and~\ref{fus} prove it by comparing degrees and values at \(z_{i+1}=q^{\pm2}z_i\). Section~\ref{proofhom} takes the homogeneous limit, including a short proof that the vector is the ground state, and Section~\ref{malm} evaluates \eqref{LT}. Section~\ref{torus} contains the hypotheses and the proof of Theorem~\ref{cond}.

\section{The polynomial solution and two bilinear forms}\label{qkz}

Throughout Sections~\ref{qkz}--\ref{fus}, \(N=2n+1\) and \(q=\ee^{2\pi\ii/3}\). A set \(a\subset\{1,\dots,N\}\) labels the basis vector \(e_a\) with down spins exactly on \(a\). For \(z=(z_1,\dots,z_N)\) put \(z^a=\prod_{j\in a}z_j\), \(\rev z=(z_N,\dots,z_1)\) and \(\rev a=\{N+1-j:j\in a\}\). The transposition \(s_i\) exchanges \(z_i\) and \(z_{i+1}\).

Let \(\cR_i(x)\) act on sites \(i,i+1\) as the scalar \(a(x)\) on equal spins and, in the ordered basis \((\up\dn,\dn\up)\), as
\begin{equation}\label{R}
 \begin{pmatrix}c'&b\\ b&c\end{pmatrix},\qquad
 a=\frac{qx-q^{-1}}{q-q^{-1}x},\quad b=\frac{x-1}{q-q^{-1}x},\quad c=\frac{(q-q^{-1})x}{q-q^{-1}x},\quad c'=\frac{q-q^{-1}}{q-q^{-1}x}.
\end{equation}
One checks \(\cR_i(x)\cR_i(1/x)=1\). By \cite[Proposition 1 and (14)]{RSZ} there is a vector \(\Psi(z)=\sum_{|a|=n}\Psi_a(z)e_a\) with polynomial entries such that
\begin{gather}
 \cR_i(z_{i+1}/z_i)\,\Psi(z)=\Psi(s_iz)\qquad(1\le i<N),\label{ex}\\
 \Psi_{\{1,\dots,n\}}(z)=\prod_{i\le n}z_i\prod_{1\le i<j\le n}(qz_i-q^{-1}z_j)\prod_{n<i<j\le N}(qz_i-q^{-1}z_j).\label{ext}
\end{gather}
These two properties determine \(\Psi\). Indeed, if \(i\in a\), \(i+1\notin a\) and \(a'=a\setminus\{i\}\cup\{i+1\}\), then \eqref{ex} reads
\begin{equation}\label{step}
 \Psi_{a'}(z)=\frac{(qz_i-q^{-1}z_{i+1})\Psi_a(s_iz)-(q-q^{-1})z_{i+1}\Psi_a(z)}{z_{i+1}-z_i},
\end{equation}
and every \(a\) with \(n\) elements is reached from \(\{1,\dots,n\}\) by such steps.

\begin{theorem}\label{inh}
Put
\begin{align*}
 \cN(z)&=\sum_{|a|=n}z^{-a}\,\Psi_{\rev a}(\rev z)\,\Psi_a(z),\\
 \cX(z)&=\frac1{z_2\cdots z_N}\sum_{\substack{a\subset\{2,\dots,N\}\\|a|=n}}\Psi_{\rev a}(\rev z)\,\Psi_{\{2,\dots,N\}\setminus a}(z).
\end{align*}
Then
\begin{equation}\label{fact}
 \cN(z)=(-1)^n\,s_N(z)\,s_N^*(z),\qquad
 \cX(z)=(-1)^n\,s_{N-1}(z_2,\dots,z_N)\,s_{N+1}(z_1,z_1,z_2,\dots,z_N).
\end{equation}
\end{theorem}

At equal parameters the entries of \(\Psi\) are invariant under reversal, so \(\cN\) becomes the sum of squares of the components and \(\cX\) the sum of products of a component with the component of the spin-flipped state after a flip at site 1. The powers of \(z\) are what makes both forms symmetric.

\section{Degrees and symmetry}\label{deg}

\begin{lemma}\label{l1}
\(\Psi_a=z^a\widehat\Psi_a\) with a polynomial \(\widehat\Psi_a\), and \(\Psi_a\) has degree at most \(n\) in each single variable.
\end{lemma}
\begin{proof}
Both statements hold for \eqref{ext}. Assume them for \(a\) and make the step \eqref{step}. Since \((s_iz)^a=z^{a'}\) and \(z_{i+1}z^a=z_iz^{a'}\), division by \(z^{a'}\) gives
\[
 \widehat\Psi_{a'}(z)=\frac{(qz_i-q^{-1}z_{i+1})\widehat\Psi_a(s_iz)-(q-q^{-1})z_i\widehat\Psi_a(z)}{z_{i+1}-z_i}.
\]
The numerator vanishes at \(z_i=z_{i+1}\), so the quotient is a polynomial. In \eqref{step} the numerator has degree at most \(n+1\) in \(z_i\) and in \(z_{i+1}\), and at most \(n\) in every other variable. Division by \(z_{i+1}-z_i\) lowers the first two degrees by one.
\end{proof}

\begin{lemma}\label{l2}
\(\cN\) is a symmetric polynomial of degree at most \(2n\) in each variable. \(\cX\) is a polynomial, symmetric in \(z_2,\dots,z_N\), of degree at most \(2n-1\) in each of these.
\end{lemma}
\begin{proof}
Let \(L_a(z)=z^{-a}\Psi_{\rev a}(\rev z)=\widehat\Psi_{\rev a}(\rev z)\) and let \(D(z)\) be the diagonal matrix with entries \(z^a\). Fix \(1\le i<N\). By \eqref{ex} at the sites \(N-i,N-i+1\) for \(\rev z\), the vector \(\Psi^r(z)_a=\Psi_{\rev a}(\rev z)\) satisfies \(\Psi^r(s_iz)=P\cR_i(x)P\,\Psi^r(z)\) with \(x=z_i/z_{i+1}\) and \(P\) the exchange of the two sites. On \((\up\dn,\dn\up)\) the matrix \(P\cR_i(x)P\) is \(\begin{pmatrix}c&b\\b&c'\end{pmatrix}\), and \(D(z)\) is \(\operatorname{diag}(z_{i+1},z_i)\) up to a common factor. As \(c=xc'\),
\[
 D(s_iz)^{-1}\,P\cR_i(x)P\,D(z)=\cR_i(x),
\]
which is a symmetric matrix. So \(L(s_iz)=L(z)\cR_i(z_i/z_{i+1})\) as row vectors. With \eqref{ex} and \(\cR_i(x)\cR_i(1/x)=1\) this shows that \(\cN=L\Psi\) is invariant under \(s_i\).

For the second form let \(\Psi^F(z)_b=z^b\,\Psi_{b^c}(z)\) for \(|b|=n+1\), where \(b^c\) is the complement. The spin flip also turns the block of \(\cR_i(x)\) into \(\begin{pmatrix}c&b\\b&c'\end{pmatrix}\), now with \(x=z_{i+1}/z_i\), and conjugation by \(D\) restores it: \(D(s_iz)\begin{pmatrix}c&b\\b&c'\end{pmatrix}D(z)^{-1}\) has diagonal entries \(cz_i/z_{i+1}=c'\) and \(c'z_{i+1}/z_i=c\) and off-diagonal entries \(b\). Hence \(\cR_i(z_{i+1}/z_i)\Psi^F(z)=\Psi^F(s_iz)\). The operator \(\sigma^+_1\) commutes with \(\cR_i\) for \(i\ge2\). So \(L(z)\sigma_1^+\Psi^F(z)=\sum_{a\not\ni1}L_a(z)\Psi^F(z)_{a\cup1}\) is invariant under \(s_i\) for \(i\ge2\). It equals
\[
 z_1\sum_{a\not\ni1}\Psi_{\rev a}(\rev z)\,\Psi_{\{2,\dots,N\}\setminus a}(z)=z_1z_2\cdots z_N\,\cX(z),
\]
which proves the symmetry of \(\cX\).

By Lemma~\ref{l1}, \(\cN=\sum_az^a\,\widehat\Psi_{\rev a}(\rev z)\widehat\Psi_a(z)\) is a polynomial. The degree in \(z_j\) of the term \(a\) is at most \(1+2(n-1)\) if \(j\in a\) and at most \(2n\) otherwise. Similarly \(\cX=\sum_a\widehat\Psi_{\rev a}(\rev z)\widehat\Psi_{\{2,\dots,N\}\setminus a}(z)\). For \(j\ge2\) exactly one of \(a\) and \(\{2,\dots,N\}\setminus a\) contains \(j\), so the degree in \(z_j\) is at most \((n-1)+n\).
\end{proof}

\section{Fusion of two sites}\label{fus}

At \(z_{i+1}=q^2z_i\) the matrix \(\cR_i\) degenerates and removes two sites from the ring. Let \(u=e_{\up\dn}-q^{-1}e_{\dn\up}\), a vector on two sites.

\begin{lemma}\label{l3}
Let \(1\le i<N\), \(z_i=\zeta\), \(z_{i+1}=q^2\zeta\), and let \(z'\) be the list of the other \(N-2\) variables. Then
\[
 \Psi(z)=u_{i,i+1}\otimes f(z',\zeta)\,\Psi^{(N-2)}(z'),\qquad f=(-1)^{n+1}\zeta\prod_{x\in z'}(x-q\zeta).
\]
\end{lemma}
\begin{proof}
At \(x=q^{-2}\) we have \(a(x)=0\), and by \eqref{R}
\begin{equation}\label{proj}
 \cR_i(q^{-2})=\frac{q-q^{-1}}{q-1}\,u\,u^{t}.
\end{equation}
Since \((s_iz)_{i+1}/(s_iz)_i=q^{-2}\), the relation \eqref{ex} at \(s_iz\) gives \(\Psi(z)=\cR_i(q^{-2})\Psi(s_iz)=u_{i,i+1}\otimes\Phi\) for some vector \(\Phi\) on the other sites.

The vector \(\Phi\) does not depend on \(i\). For a third variable \(w\) put \(x=\zeta/w\) and \(y=q^2x\). On three consecutive sites \eqref{ex} gives
\[
 \Psi(\dots,\zeta,q^2\zeta,w,\dots)=\cR_2(y)\cR_1(x)\,\Psi(\dots,w,\zeta,q^2\zeta,\dots),
\]
and it suffices that \(\cR_2(y)\cR_1(x)(e_s\otimes u)=u\otimes e_s\) for \(s=\up,\dn\). For \(s=\up\) the coefficients of \(e_{\dn\up\up},e_{\up\up\dn},e_{\up\dn\up}\) on the left are
\[
 -q^{-1}b(x)a(y),\qquad a(x)c'(y)-q^{-1}c'(x)b(y),\qquad a(x)b(y)-q^{-1}c'(x)c(y),
\]
and for \(s=\dn\) those of \(e_{\up\dn\dn},e_{\dn\dn\up},e_{\dn\up\dn}\) are
\[
 b(x)a(y),\qquad c(x)b(y)-q^{-1}a(x)c(y),\qquad c(x)c'(y)-q^{-1}a(x)b(y).
\]
The common denominator is \((q-q^{-1}x)(q-qx)=x^2+qx+q^2\). From \(q^3=1\) and \((q-q^{-1})^2=-3\) one finds
\begin{gather*}
 b(x)a(y)=1,\qquad a(x)c'(y)=q^{-1}c'(x)b(y),\qquad c(x)b(y)=q^{-1}a(x)c(y),\\
 q\,c(x)c'(y)=q^{-1}c'(x)c(y),\qquad a(x)b(y)-q^{-1}c'(x)c(y)=1,
\end{gather*}
which are the required values.

So \(\Phi=\Phi(z',\zeta)\) is defined with the pair inserted at any place. For two neighbours in \(z'\), insert the pair elsewhere. Then \eqref{ex} for \(\Psi\) becomes \eqref{ex} for \(\Phi\) on \(N-2\) sites. To find \(\Phi\) take \(i=n\). The component of \(u_{n,n+1}\otimes\Phi\) with down spins on \(\{1,\dots,n\}\) is \(-q^{-1}\Phi_{\{1,\dots,n-1\}}\). By \eqref{ext},
\[
 \Phi_{\{1,\dots,n-1\}}=-q\,\zeta\prod_{i<n}(qz_i-q^{-1}\zeta)\prod_{j>n+1}(q^3\zeta-q^{-1}z_j)\;\Psi^{(N-2)}_{\{1,\dots,n-1\}}(z').
\]
Since \(q^{-1}=q^2\), the factors are \(q(z_i-q\zeta)\), of which there are \(n-1\), and \(-q^2(z_j-q\zeta)\), of which there are \(n\). The constants combine to \(-q\cdot q^{n-1}(-q^2)^n=(-1)^{n+1}\). Thus \(\Phi_{\{1,\dots,n-1\}}=f\,\Psi^{(N-2)}_{\{1,\dots,n-1\}}(z')\). As \(f\) is symmetric in \(z'\), the recursion \eqref{step} carries the equality to every component.
\end{proof}

\begin{lemma}\label{l4}
With \(z_n=\zeta\), \(z_{n+1}=q^2\zeta\) and \(z'\) the other variables,
\begin{align*}
 \cN^{(n)}(z)&=q\zeta\prod_{x\in z'}(x-q\zeta)^2\;\cN^{(n-1)}(z')&&(n\ge1),\\
 \cX^{(n)}(z)&=-\prod_{x\in z'}(x-q\zeta)^2\;\cX^{(n-1)}(z')&&(n\ge2).
\end{align*}
\end{lemma}
\begin{proof}
Put \(w=\rev z\), so \(w_{n+1}=q^2\zeta\) and \(w_{n+2}=\zeta\). By \eqref{ex} and \eqref{proj},
\[
 \Psi(s_{n+1}w)=\frac{q-q^{-1}}{q-1}\,u_{n+1,n+2}\otimes\langle u,\Psi(w)\rangle,
\]
where \(\langle u,\cdot\rangle\) is the contraction \(\Psi_{\up\dn}-q^{-1}\Psi_{\dn\up}\) at the sites \(n+1,n+2\). By Lemma~\ref{l3} at \(i=n+1\) the left side is \(u\otimes f\,\Psi^{(N-2)}(\rev z')\). Therefore
\begin{equation}\label{contr}
 \langle u,\Psi(w)\rangle=\frac{q-1}{q-q^{-1}}\,f\,\Psi^{(N-2)}(\rev z')=-q^2f\,\Psi^{(N-2)}(\rev z').
\end{equation}
By Lemma~\ref{l3} at \(i=n\), \(\Psi(z)=u_{n,n+1}\otimes f\,\Psi^{(N-2)}(z')\).

In \(\cX\) only those \(a\) contribute for which exactly one of \(n,n+1\) lies in the complement of \(a\). If \(n\in a\), the complement contains \(n+1\), with coefficient \(1\) in \(u\), and \(n+2\in\rev a\). If \(n+1\in a\), the coefficient is \(-q^{-1}\) and \(n+1\in\rev a\). The two contributions add up to \(\langle u,\Psi(w)\rangle\), so by \eqref{contr}
\[
 z_2\cdots z_N\,\cX^{(n)}(z)=-q^2f^2\,(z'_2\cdots z'_{N-2})\,\cX^{(n-1)}(z').
\]
Here \(n\ge2\) ensures that site 1 is not in the pair. Divide by \(z_nz_{n+1}=q^2\zeta^2\) and use \(f^2=\zeta^2\prod(x-q\zeta)^2\).

In \(\cN\) the terms with \(n+1\in a\) carry the coefficient \(1\) of \(u\) and \(z_{n+1}^{-1}=q^{-2}\zeta^{-1}\), with \(n+1\in\rev a\). Those with \(n\in a\) carry \(-q^{-1}\) and \(\zeta^{-1}\), with \(n+2\in\rev a\). As \(q^{-2}=(-q^{-1})(-q^{-1})\), their sum is \(-q^{-1}\zeta^{-1}\langle u,\Psi(w)\rangle\), and \eqref{contr} gives the factor \(-q^{-1}\zeta^{-1}(-q^2)f^2=q\zeta\prod(x-q\zeta)^2\).
\end{proof}

\begin{lemma}\label{l5}
If \(x_1=\zeta\) and \(x_2=q^2\zeta\), then
\[
 s_m(x)=\prod_{j\ge3}(x_j-q\zeta)\,s_{m-2}(x_3,\dots,x_m),\qquad
 s_m^*(x)=-q\zeta\prod_{j\ge3}(x_j-q\zeta)\,s_{m-2}^*(x_3,\dots,x_m),
\]
the first for \(m\ge2\), the second for odd \(m\ge3\).
\end{lemma}
\begin{proof}
The exponents of \(s_m\) are \(0,1\) and \(3+E_j\) with \(j\le m-2\). Replace each monomial \(t^{3+e}\) by \((t^3-\zeta^3)t^e\), a unitriangular change of columns. The new functions vanish at \(\zeta\) and at \(q^2\zeta\). The numerator becomes \((q^2\zeta-\zeta)\prod_{j\ge3}(x_j^3-\zeta^3)\) times that of \(s_{m-2}\), and the denominator is \((q^2\zeta-\zeta)\prod_{j\ge3}(x_j-\zeta)(x_j-q^2\zeta)\) times that of \(s_{m-2}\). For \(s^*_m\) the exponents are \(0,2\) and \(3+E^*_j\), and the first factor of the numerator is \(q^4\zeta^2-\zeta^2=(q-1)\zeta^2\). Divided by \((q^2-1)\zeta\) it is \(\zeta/(q+1)=-q\zeta\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{inh}]
Let \(\cN'\) and \(\cX'\) be the right sides of \eqref{fact}. They have the symmetries of Lemma~\ref{l2}. The largest part of the partitions of \(s_{2n+1},s^*_{2n+1},s_{2n+2}\) is \(n\) and that of \(s_{2n}\) is \(n-1\), so the degrees of \(\cN'\) in \(z_j\) and of \(\cX'\) in \(z_j\), \(j\ge2\), are at most \(2n\) and \(2n-1\). By Lemma~\ref{l5} they satisfy the recursions of Lemma~\ref{l4}. For \(\cX'\) the variable \(z_1\) contributes its factor \((z_1-q\zeta)^2\) through the second Schur function alone, where it occurs twice.

For \(n=0\), \(\cN=1=\cN'\). Let \(n\ge1\) and assume the claim for \(n-1\). By symmetry and Lemma~\ref{l4}, \(\cN-\cN'\) vanishes at \(z_{n+1}=q^2z_j\) for every \(j\ne n+1\), and after exchanging the two variables also at \(z_{n+1}=q^{-2}z_j\). For generic values of the other variables these are \(2(N-1)=4n>2n\) distinct zeros of a polynomial of degree at most \(2n\) in \(z_{n+1}\), so it is zero.

For \(n=0\), \(\cX=1=\cX'\). For \(n=1\) the components are \(\Psi_{\{1\}}=z_1(qz_2-q^{-1}z_3)\), \(\Psi_{\{2\}}=z_2(q^{-2}z_3-q^2z_1)\), \(\Psi_{\{3\}}=z_3(qz_1-q^{-1}z_2)\), and
\begin{align*}
 \cX&=(qz_1-q^2z_3)(qz_1-q^2z_2)+(qz_2-q^2z_1)(qz_3-q^2z_1)\\
 &=-(z_1^2+2z_1z_2+2z_1z_3+z_2z_3)=-s_2(z_2,z_3)\,s_4(z_1,z_1,z_2,z_3),
\end{align*}
since \(s_2=1\) and \(s_4\) is the second elementary symmetric function. For \(n\ge2\) the zeros of \(\cX-\cX'\) at \(z_{n+1}=q^{\pm2}z_j\), \(j\in\{2,\dots,N\}\setminus\{n+1\}\), number \(2(N-2)=4n-2>2n-1\), and the induction closes in the same way.
\end{proof}

\section{The homogeneous ring}\label{proofhom}

\paragraph{The vector is an eigenvector.} Let \(\Sigma\) be the operator of left rotation of the ring. At \(q^3=1\) the cyclicity relation \cite[Proposition 3]{RSZ} reads \(\Sigma\Psi(z_1,\dots,z_N)=\Psi(z_2,\dots,z_N,z_1)\). Applying \eqref{ex} at the last two sites to the rotated list shows that \eqref{ex} also holds for the pair of sites \((N,1)\), with the ratio \(z_1/z_N\). Let \(\mathbf 1=(1,\dots,1)\). Differentiate these \(N\) relations at \(\mathbf 1\) with respect to the first variable of the pair. With \(\partial_i=(\partial\Psi/\partial z_i)(\mathbf 1)\) this gives \(\cR_i'(1)\Psi(\mathbf 1)=\partial_i-\partial_{i+1}\), indices modulo \(N\), and hence \(\sum_{i\in\Z/N}\cR_i'(1)\,\Psi(\mathbf 1)=0\). By \eqref{R}, \((q-q^{-1})\cR_i'(1)\) is \(-1\) on equal spins and \(\begin{pmatrix}q^{-1}&1\\1&q\end{pmatrix}\) on \((\up\dn,\dn\up)\). Around the ring there are as many pairs \(\up\dn\) as \(\dn\up\), and \(q+q^{-1}=-1\). So
\[
 (q-q^{-1})\sum_{i\in\Z/N}\cR_i'(1)=-H-\tfrac34N,\qquad H\,\Psi(\mathbf 1)=-\tfrac34N\,\Psi(\mathbf 1).
\]
This is the homogeneous case of \cite[Proposition 4]{RSZ}. By \eqref{ext}, \(\Psi_{\{1,\dots,n\}}(\mathbf 1)=(q-q^{-1})^{n^2}\ne0\).

\paragraph{It is the ground state.} This is due to Yang and Fendley \cite{YF} and Veneziano and Wosiek \cite{VW}, who found a supersymmetry that relates rings of different lengths. For translation-invariant states it amounts to an elementary identity, which we include. Let \(N\ge3\) be odd and \(\varphi\) a real translation-invariant vector. Let \(\mathsf q\varphi\) be the vector on \(N+1\) sites obtained by replacing a down spin at site 1 by \(\up\up\), and \(\mathsf q^*\varphi\) the vector on \(N-1\) sites obtained by replacing \(\up\up\) at the sites \(1,2\) by a down spin. Components without the required spins are dropped. With \(\Sigma\) the rotation of the ring in question, put
\[
 S_+=\sum_{j=0}^{N}(-1)^j\langle\mathsf q\varphi,\Sigma^j\mathsf q\varphi\rangle,\qquad
 S_-=\sum_{j=0}^{N-2}(-1)^j\langle\mathsf q^*\varphi,\Sigma^j\mathsf q^*\varphi\rangle .
\]

\begin{lemma}\label{susy}
\(\langle\varphi,(H+\frac34N)\varphi\rangle=N(S_++S_-)\ge0\).
\end{lemma}
\begin{proof}
Both rings have even length, so \((-1)^j\Sigma^j\) is a representation of the cyclic group and \(S_\pm\) are nonnegative multiples of squared norms of projections. For the identity, let \(p_{\up\up}\) and so on be the squared norms of the parts of \(\varphi\) with the indicated spins at the sites \(1,2\), and \(p_\dn\) likewise at site 1. Let \(h=\sum_\zeta\varphi(\dn\up\zeta)\varphi(\up\dn\zeta)\). By \eqref{H} and translation invariance,
\[
 \tfrac1N\langle\varphi,(H+\tfrac34N)\varphi\rangle=p_{\up\up}+p_{\dn\dn}+\tfrac12(p_{\up\dn}+p_{\dn\up})-2h=p_{\up\up}+p_\dn-2h .
\]
The terms \(j=0\) are \(p_\dn\) and \(p_{\up\up}\). In \(S_+\) the terms \(j=1\) and \(j=N\) involve overlapping pairs \(\up\up\up\) and equal \(-h\) each. For \(2\le j\le N-1\) the two pairs are disjoint and the term is
\[
 (-1)^j\sum_{A,B}\varphi(\dn A\up\up B)\,\varphi(\dn B\up\up A),\qquad |A|=j-2,\quad |B|=N-1-j .
\]
In \(S_-\) the term \(1\le i\le N-2\) is \((-1)^i\sum\varphi(\up\up A\dn B)\varphi(\up\up B\dn A)\) with \(|A|=i-1\), \(|B|=N-2-i\). By translation invariance \(\varphi(\up\up A\dn B)=\varphi(\dn B\up\up A)\) and \(\varphi(\up\up B\dn A)=\varphi(\dn A\up\up B)\). So the terms with \(j=i+1\) cancel.
\end{proof}

The off-diagonal entries of \(-H\) are nonnegative and connect each sector of fixed \(S^z\). By the Perron--Frobenius theorem the lowest eigenvalue in a sector is simple, with a positive eigenvector, which is then translation invariant. Lemma~\ref{susy} shows that every eigenvalue of \(H\) is at least \(-3N/4\) (for \(N=1\) this is clear). So the vector \(\psi=(q-q^{-1})^{-n^2}\Psi(\mathbf 1)\), with \(\psi_{\{1,\dots,n\}}=1\), is the positive ground state in the sector \(S^z=\frac12\).

\begin{proof}[Proof of Theorem~\ref{hom}]
By rotation take \(j=1\). \(H\) commutes with the reversal of the ring and with the global spin flip. So \(\psi_{\rev a}=\psi_a\), \(v_+=\psi/|\psi|\), and \(v_-\) is its spin flip. In \(\langle v_+,\sigma^x_1v_-\rangle\) only \(\sigma^+_1\) contributes, and
\[
 \langle v_+,\sigma^+_1v_-\rangle=|\psi|^{-2}\sum_{a\not\ni1}\psi_a\,\psi_{\{2,\dots,N\}\setminus a}=\frac{\cX(\mathbf 1)}{\cN(\mathbf 1)}=\frac{s_{N-1}(\mathbf 1)\,s_{N+1}(\mathbf 1)}{s_N(\mathbf 1)\,s^*_N(\mathbf 1)} ,
\]
since \(\cX(\mathbf 1)\) and \(\cN(\mathbf 1)\) both carry the factor \((q-q^{-1})^{2n^2}\). The partition of \(s_N^*\) is the complement of that of \(s_N\) in the rectangle with \(N\) rows of length \(n\). The two representations of \(GL_N\) are dual to each other up to a power of the determinant, so \(s^*_N(\mathbf 1)=s_N(\mathbf 1)\).

Weyl's dimension formula is \(s_m(\mathbf 1)=\prod_{i<j\le m}\frac{E_j-E_i}{j-i}\), so \(s_{m+1}(\mathbf 1)/s_m(\mathbf 1)=\frac1{m!}\prod_{i\le m}(E_{m+1}-E_i)\). For \(m=2n\) we have \(E_{m+1}=3n\), and the product is \(\prod_{k=1}^n3k(3k-1)\). For \(m=2n+1\) we have \(E_{m+1}=3n+1\), and the product is \(\prod_{k=1}^n(3k+1)3k\) times the last factor \((3n+1)-3n=1\). The quotient of the second ratio by the first is \(\frac1{2n+1}\prod_{k=1}^n\frac{3k+1}{3k-1}\). The expression with Gamma functions follows, and Stirling's formula gives \(\frac{\Gamma(2/3)}{\Gamma(4/3)}\,\frac{n^{2/3}}{2n}\sim\kappa N^{-1/3}\).
\end{proof}

The same evaluation gives the norm and the unnormalized overlap. With \((q-q^{-1})^2=-3\) and \(s_{2n}(\mathbf 1)=3^{n(n-1)/2}A_n\), see \cite[(1.8), (1.13)]{DZZ},
\begin{equation}\label{asm}
 |\psi|^2=3^{-n^2}s_N(\mathbf 1)^2,\qquad
 \sum_{a\not\ni1}\psi_a\,\psi_{\{2,\dots,N\}\setminus a}=A_nA_{n+1}.
\end{equation}
The first is Conjecture 3 of \cite{RS}. It is obtained in \cite[(4.19)]{DZZ} and also follows from \cite[(69)]{Can}. By a theorem of Okada, quoted in \cite[(1.3)]{DZZ}, its value is \(A_{\rm HT}(2n+1)\). This gives \eqref{ht}.

\section{The closed form of the amplitude}\label{malm}

\begin{proof}[Proof of Proposition~\ref{closed}]
At \(\eta=\frac23\) the prefactor in \eqref{LT} is \(\frac92\), and the bracket is \(\Gamma(1)/(2\sqrt\pi\,\Gamma(\frac32))=1/\pi\). Since \(\sinh\frac{2t}3=2\sinh\frac t3\cosh\frac t3\), the integral in the exponent is
\[
 \int_0^\infty\frac{\dd t}t\left(\frac{2\sinh\frac t3}{\sinh t}-\frac23\ee^{-2t}\right)
 =2\int_0^\infty\frac{\dd x}x\left(\frac{\ee^{-x/3}-\ee^{-2x/3}}{1-\ee^{-x}}-\frac13\ee^{-x}\right),\qquad x=2t .
\]
Malmst\'en's formula
\[
 \log\Gamma(z)=\int_0^\infty\frac{\dd x}x\left((z-1)\ee^{-x}-\frac{\ee^{-x}-\ee^{-zx}}{1-\ee^{-x}}\right)
\]
at \(z=\frac13\) and \(z=\frac23\) shows that this equals \(2\log\bigl(\Gamma(\frac13)/\Gamma(\frac23)\bigr)\). Therefore \(2A=\frac92\,\pi^{-2/3}\,\Gamma(\frac23)^2/\Gamma(\frac13)^2\). The second equality in \eqref{A} follows from \(\Gamma(\frac43)=\frac13\Gamma(\frac13)\).
\end{proof}

\section{From the odd ring to the correlation amplitude}\label{torus}

\subsection{The six-vertex model and the hypotheses}\label{hyp}

Fix \(1\le c\le2\) and put \(\Delta=1-c^2/2=\cos\pi\eta\), so \(\eta\in[\frac13,1]\). In the six-vertex model on a torus two arrows enter and two leave each vertex. The two configurations with alternating arrows have weight \(c\), the other four weight one. Let \(Z_{L,M}\) be the partition function on the torus with \(L\) vertical edges in a row and \(M\) rows. We allow \(L\) and \(M\) of any parity. Then \(Z_{L,M}=\Tr V_L^M\), where the row matrix \(V_L\) acts on the arrows of \(L\) vertical edges. We read an up arrow as an up spin. The following facts are standard. For the relation to the spin chain see \cite{MW} and \cite[\S2]{RSZ}.
\begin{itemize}
\item \(V_L\) has nonnegative entries and preserves \(S^z\). It is symmetric, by reflection in a horizontal line followed by reversal of all arrows. It commutes with rotations of the ring and with the reversal of all arrows, which exchanges the blocks \(S^z=k\) and \(S^z=-k\). Each block is primitive.
\item \(V_L\) commutes with \(H\) in \eqref{H}, for every \(L\). In each block both have a positive eigenvector, for the largest eigenvalue of \(V_L\) and the lowest of \(H\). So these eigenvectors agree. Let \(v_k\) be the positive unit vector of the block \(S^z=k\). As in Theorem~\ref{cond},
\[
 F_L=\langle v_1,\sigma^+_1v_0\rangle\quad(L\text{ even}),\qquad F_L=\langle v_{1/2},\sigma^+_1v_{-1/2}\rangle\quad(L\text{ odd}).
\]
\item The weights are invariant under a rotation of the torus by a right angle, so \(Z_{L,M}=Z_{M,L}\).
\end{itemize}

A \emph{defect} is an edge whose two halves carry opposite arrows, both pointing away from its midpoint (a source) or both towards it (a sink), with weight one. On a vertical edge this is the insertion of \(\sigma^+\) or \(\sigma^-\) between two rows. For a set \(S\) of defects let \(\zeta_{L,M}(S)\) be the partition function with the defects \(S\), divided by \(Z_{L,M}\). A pair of vertical defects in one row, at distance \(r\), describes \(\sigma^+_0\sigma^-_r\).

Now we describe the expected limit. Let \(\vartheta_1(v|\ii\tau)=2\sum_{m\ge0}(-1)^m\ee^{-\pi\tau(m+1/2)^2}\sin(2m+1)\pi v\), let \(\mathsf D(\tau)=\ee^{-\pi\tau/12}\prod_{m\ge1}(1-\ee^{-2\pi m\tau})\) be Dedekind's function at \(\ii\tau\), and for \(\varepsilon=\pm1\) put
\begin{gather}
 z_\varepsilon(\tau)=\mathsf D(\tau)^{-2}\sum_{j\in\Z}\varepsilon^j\ee^{-\pi\tau j^2/\eta}\sum_{k\in\Z}\ee^{-\pi\eta\tau k^2},\label{z}\\
 \cE^\varepsilon_\tau(u,s)=\left|\frac{2\pi\,\vartheta_1(u+\ii s|\ii\tau)}{\vartheta_1'(0|\ii\tau)}\right|^{-\eta}
 \frac{\sum_k\ee^{-\pi\eta\tau k^2+2\pi\eta sk}}{\sum_k\ee^{-\pi\eta\tau k^2}}\;
 \frac{\sum_j\varepsilon^j\ee^{-\pi\tau j^2/\eta}\cos2\pi ju}{\sum_j\varepsilon^j\ee^{-\pi\tau j^2/\eta}} ,\label{E}
\end{gather}
with sums over \(\Z\). The denominators are positive. For \(\varepsilon=-1\) this follows from the triple product. The function \(\cE_\tau^\varepsilon\) has periods \(1\) in \(u\) and \(\tau\) in \(s\), because under \(s\to s+\tau\) the factor gained by the second quotient cancels the one of \(|\vartheta_1|^{-\eta}\). These are the partition function and the normalized pair function of a compact boson with a definite radius. The integers \(k\) are the values of \(S^z\) and the \(j\) are electric charges. An odd number of rows gives the electric sector \(j\) the sign \((-1)^j\).

Let \(N\to\infty\) through even integers and \(M\to\infty\) with \(M/N\to\tau\in(0,\infty)\) and \((-1)^M=\varepsilon\) fixed. The hypotheses, for the given \(c\), are as follows.
\begin{enumerate}
\item[(S1)] There is a constant \(f\) such that \(\ee^{-fNM}Z_{N,M}\to z_\varepsilon(\tau)\).
\item[(S2)] Consider a source and a sink on two edges of the same direction, vertical or horizontal, and let \((Nu,Ns)\) be the displacement of the sink from the source. For every \(d>0\) the ratios \(F_N^{-2}\,\zeta_{N,M}\) are bounded uniformly over pairs at distance at least \(dN\). If \((u,s)\) converges to a point of the torus \(\R^2/(\Z\times\tau\Z)\) other than the origin, they converge to \(\cE^\varepsilon_\tau(u,s)\). For \(\varepsilon=-1\) we require this only if the limit of \(s\) is not in \(\tau\Z\).
\item[(S3)] For even \(M\) and every \(d>0\) there is a constant \(C\), which may depend on \(\tau\), with \(\zeta_{N,M}(S)\le CF_N^4\) if \(S\) consists of two sources and two sinks on vertical edges at mutual distance at least \(dN\).
\item[(S4)] Let \(\langle\cdot\rangle_N\) be the expectation in \(v_0\) on the ring of even length \(N\). For each \(r\) the limit \(\langle\sigma^+_0\sigma^-_r\rangle_\infty=\lim_N\langle\sigma^+_0\sigma^-_r\rangle_N\) exists and is positive, and \(\langle\sigma^+_0\sigma^-_r\rangle_N/\langle\sigma^+_0\sigma^-_r\rangle_\infty\to1\) as \(r\to\infty\), \(r/N\to0\).
\end{enumerate}

So \(F_N\) is used as the unit of defect strength, and nothing is assumed about its size. In the range \(\sqrt3\le c\le2\), which contains our case, the convergence of the height function to a Gaussian free field is the subject of \cite{DKLM,AD}. Those theorems concern the model without defects, and we do not derive (S1)--(S4) from them. The existence of the limit in (S4) is known, see \cite[\S1]{Ryan} and the references there, and positivity follows from the lower bound in \cite[Theorem 1.1]{Ryan}. The other part says that the correlation at distance \(r\) does not feel the size of a much longer ring.

\subsection{Two readings of one torus}

\begin{lemma}\label{mod}
With \(T=1/\tau\),
\begin{gather}
 z_-(\tau)=w(T):=\mathsf D(T)^{-2}\sum_{j\in\Z}\ee^{-\pi Tj^2/\eta}\sum_{k\in\Z+1/2}\ee^{-\pi\eta Tk^2},\label{w}\\
 \cE^+_{1/\tau}(s/\tau,-u/\tau)=\tau^\eta\,\cE^+_\tau(u,s),\qquad
 \cE^-_\tau(u,s)=\tau^{-\eta}\,\widehat\cE_T(s/\tau,Tu),\label{rot}
\end{gather}
where
\begin{equation}\label{Ehat}
 \widehat\cE_T(x,t)=\left|\frac{2\pi\,\vartheta_1(x+\ii t|\ii T)}{\vartheta_1'(0|\ii T)}\right|^{-\eta}
 \frac{\sum_{k\in\Z+1/2}\ee^{-\pi\eta Tk^2+2\pi\eta tk}}{\sum_{k\in\Z+1/2}\ee^{-\pi\eta Tk^2}}\;
 \frac{\sum_{j\in\Z}\ee^{-\pi Tj^2/\eta}\cos2\pi jx}{\sum_{j\in\Z}\ee^{-\pi Tj^2/\eta}} .
\end{equation}
\end{lemma}
\begin{proof}
Poisson summation gives, for real \(y\),
\begin{equation}\label{poisson}
 \sum_{j\in\Z}\ee^{-\pi\tau j^2/\eta}\,\ee^{2\pi\ii jy}=\Bigl(\frac\eta\tau\Bigr)^{1/2}\sum_{k\in\Z}\ee^{-\pi\eta T(k-y)^2}.
\end{equation}
At \(y=\frac12\) the right side is a sum over \(\Z+\frac12\). Apply the same formula to the sum over \(k\) in \eqref{z}. The two prefactors multiply to \(T\), and \(\mathsf D(\tau)^{-2}=\tau\,\mathsf D(T)^{-2}\). This proves \eqref{w}.

The transformation of \(\vartheta_1\) gives
\[
 \left|\frac{\vartheta_1}{\vartheta_1'(0)}\right|\Bigl(\frac{s-\ii u}\tau\Big|\frac\ii\tau\Bigr)=\frac1\tau\,\ee^{\pi(u^2-s^2)/\tau}\left|\frac{\vartheta_1}{\vartheta_1'(0)}\right|(u+\ii s|\ii\tau).
\]
Completing the square and using \eqref{poisson}, the second quotient in \eqref{E} is \(\ee^{\pi\eta s^2/\tau}\) times the third quotient of \(\cE^+_{1/\tau}\) at \(s/\tau\). Likewise the third quotient of \(\cE^+_\tau\) at \(u\) is \(\ee^{-\pi\eta u^2/\tau}\) times the second quotient of \(\cE^+_{1/\tau}\) at \(-u/\tau\). The exponentials cancel and the first identity follows. For \(\varepsilon=-1\) use \eqref{poisson} with \(y=u+\frac12\). The third quotient becomes
\[
 \frac{\sum_{k\in\Z+1/2}\ee^{-\pi\eta T(k-u)^2}}{\sum_{k\in\Z+1/2}\ee^{-\pi\eta Tk^2}}=\ee^{-\pi\eta Tu^2}\,\frac{\sum_{k\in\Z+1/2}\ee^{-\pi\eta Tk^2+2\pi\eta(Tu)k}}{\sum_{k\in\Z+1/2}\ee^{-\pi\eta Tk^2}},
\]
and the exponentials cancel again. Complex conjugation of the argument of \(\vartheta_1\) does not change its modulus.
\end{proof}

\begin{lemma}\label{ratioF}
Under {\rm(S2)}, \(F_M^2/F_N^2\to\tau^{-\eta}\) if \(N,M\) are even and \(M/N\to\tau\). In particular \(F_{N+2}/F_N\to1\).
\end{lemma}
\begin{proof}
Take vertical defects at scaled displacement tending to \((u,s)\), with \(u\notin\Z\) and \(s\notin\tau\Z\), on the \(N\times M\) torus. Rotated clockwise, they are horizontal defects on the \(M\times N\) torus at displacement tending to \((s/\tau,-u/\tau)\). The two applications of (S2) and \eqref{rot} give the ratio.
\end{proof}

For the rest of this subsection \(M\) is odd and becomes the \emph{width}, and \(N\) is even. Let \(\Sigma^\pm=\sum_{j=1}^M\sigma^\pm_j\) on the ring of length \(M\), and for even \(0<r<N\) put
\begin{equation}\label{a}
 a_{N,M}(r)=\frac{\Tr\bigl(V_M^{N-r}\,\Sigma^+\,V_M^{r}\,\Sigma^-\bigr)}{M^2\,\Tr V_M^N}.
\end{equation}
By rotation invariance \(a_{N,M}(r)\) is the average of \(\zeta_{M,N}\) for a pair of vertical defects at \(r\) rows from each other over their \(M\) relative horizontal positions.

\begin{lemma}\label{avg}
Let \(N/M\to T\) and \(r/M\to t\in(0,T)\). Under {\rm(S2)},
\[
 \frac{a_{N,M}(r)}{F_{M+1}^2}\longrightarrow I_T(t):=\int_0^1\widehat\cE_T(x,t)\,\dd x .
\]
Moreover \(I_T(T/2)=\frac12+O(\ee^{-c_0T})\) as \(T\to\infty\), with some \(c_0>0\).
\end{lemma}
\begin{proof}
Rotate the torus. It becomes \(N\) wide, with \(N\) even, and \(M\) high, with \(M\) odd. The defects lie on horizontal edges at scaled displacement \((u,s)\), where \(u=r/N\to t/T\in(0,1)\) and \(s\) runs over \(M\) equally spaced values in \([0,\tau)\), \(\tau=1/T\). The pairs stay at distance at least \(dN\) for some \(d>0\). By (S2) the ratios are bounded and converge except at \(s\in\tau\Z\). So \(F_N^{-2}a_{N,M}(r)\to\tau^{-1}\int_0^\tau\cE_\tau^-(t/T,s)\,\dd s\), which is \(\tau^{-\eta}I_T(t)\) by \eqref{rot}. Lemma~\ref{ratioF} with \(M+1\) in place of \(M\) gives the first claim.

At \(t=T/2\) the leading terms of the second quotient in \eqref{Ehat} are \(k=\frac12\) above, equal to \(\ee^{\pi\eta T/4}\), and \(k=\pm\frac12\) below. The next terms above are \(k=-\frac12,\frac32\), equal to \(\ee^{-3\pi\eta T/4}\). So this quotient is \(\frac12\ee^{\pi\eta T/2}(1+O(\ee^{-\pi\eta T}))\). By the product formula for \(\vartheta_1\), the first factor is \(\ee^{-\pi\eta T/2}(1+O(\ee^{-\pi T}))\) uniformly in \(x\). The last quotient is \(1+O(\ee^{-\pi T/\eta})\).
\end{proof}

\begin{lemma}\label{top}
Assume {\rm(S1)}. There are \(T_0,c_1>0\) such that for all large odd \(M\) the largest modulus \(\widehat\Lambda_M\) of an eigenvalue of \(V_M\) is attained by exactly two eigenvalues, counted with multiplicity. Their eigenvectors are the positive vectors of two blocks \(S^z=\pm k_M\). Every other eigenvalue has modulus at most \(\ee^{-c_1/M}\widehat\Lambda_M\). For each \(T\ge T_0\), if \(N\) is even and \(N/M\to T\), all limit points of \(\Tr V_M^N/\widehat\Lambda_M^N\) are \(2+O(\ee^{-c_0T})\).
\end{lemma}
\begin{proof}
By (S1), rotation and \eqref{w}, \(\ee^{-fNM}\Tr V_M^N\to w(T)\). For large \(T\) the sum over \(\Z+\frac12\) in \eqref{w} is dominated by \(k=\pm\frac12\), so
\[
 w(T)=\ee^{\pi T/6-\pi\eta T/4}\bigl(2+O(\ee^{-c_0T})\bigr),
\]
after decreasing \(c_0\). Let \(p_i=\lambda_i^N/\Tr V_M^N\), where \(\lambda_i\) runs over the eigenvalues of \(V_M\). These are nonnegative numbers with sum one, and
\[
 \sum_ip_i^2=\frac{\Tr V_M^{2N}}{(\Tr V_M^N)^2}\longrightarrow\frac{w(2T)}{w(T)^2}=\frac12+O(\ee^{-c_0T}).
\]
Since \(\max_ip_i\ge\sum_ip_i^2\), the largest \(p_i\) is at least \(\frac12-\varepsilon_T\) for large \(M\), with \(\varepsilon_T=O(\ee^{-c_0T})\). On an odd ring \(S^z\) is never zero, and arrow reversal exchanges the blocks \(k\) and \(-k\). So every value \(p_i\) occurs at least twice, and \(\max_ip_i\le\frac12\). If \(\varepsilon_T<\frac16\), the maximum is therefore attained exactly twice, in two blocks \(\pm k_M\), and the other \(p_i\) add up to at most \(2\varepsilon_T\). The largest modulus in a block is its Perron eigenvalue, which identifies the eigenvectors. Any other eigenvalue satisfies \((|\lambda|/\widehat\Lambda_M)^N\le2\varepsilon_T/(\frac12-\varepsilon_T)\). Fix \(T_0\) such that this is at most \(\frac12\) for \(T\ge T_0\), and use it with \(N/M\to T_0\) to get the gap. The last claim is \(\Tr V_M^N/\widehat\Lambda_M^N=1/\max_ip_i\).
\end{proof}

\begin{proposition}\label{oddeven}
Under {\rm(S1)} and {\rm(S2)}, \(F_L/F_{L+1}\to1\) as \(L\to\infty\).
\end{proposition}
\begin{proof}
By Lemma~\ref{ratioF} it suffices that \(F_M/F_{M+1}\to1\) for odd \(M\). Multiply \(V_M\) by a constant so that \(\widehat\Lambda_M=1\). Fix \(T\ge2T_0\) and let \(N/M\to T\) with \(N\) divisible by 8. In an orthonormal basis of eigenvectors of \(V_M\), with eigenvalues \(\lambda,\mu\),
\begin{equation}\label{spec}
 a_{N,M}(N/2)\,\Tr V_M^N=\frac1{M^2}\sum_{\lambda,\mu}|\lambda\mu|^{N/2}\,|\langle\lambda|\Sigma^+|\mu\rangle|^2=:X+Y,
\end{equation}
where \(X\) collects the terms with \(|\lambda|=|\mu|=1\). In every term of \(Y\) one of the moduli is at most \(\ee^{-c_1/M}\), so
\[
 Y\le\ee^{-c_1N/4M}\,\frac1{M^2}\sum_{\lambda,\mu}|\lambda\mu|^{N/4}\,|\langle\lambda|\Sigma^+|\mu\rangle|^2
 =\ee^{-c_1N/4M}\,a_{N/2,M}(N/4)\,\Tr V_M^{N/2}.
\]
By Lemmas~\ref{avg} and~\ref{top} the product of the last two factors is at most \(CF_{M+1}^2\) for large \(M\), with \(C\) independent of \(T\). By the same lemmas the left side of \eqref{spec} is \(F_{M+1}^2\bigl(1+O(\ee^{-c_0T/2})+o(1)\bigr)\) as \(M\to\infty\). Hence
\[
 X/F_{M+1}^2=1+O(\ee^{-c_2T})+o(1)
\]
for some \(c_2>0\). But \(X\) depends on neither \(N\) nor \(T\). Let \(M\to\infty\) and then \(T\to\infty\) to get \(X/F_{M+1}^2\to1\). In particular \(X>0\) for large \(M\). As \(\Sigma^+\) raises \(S^z\) by one, and the two top eigenvectors lie in the blocks \(\pm k_M\), we must have \(k_M=\frac12\) and
\[
 X=M^{-2}\langle v_{1/2},\Sigma^+v_{-1/2}\rangle^2=F_M^2 ,
\]
because the two vectors are rotation invariant. All quantities are positive.
\end{proof}

\subsection{Correlations on the even ring and on the infinite chain}

\begin{proof}[Proof of Theorem~\ref{cond}]
\emph{Part (i).} The first statement is Proposition~\ref{oddeven}. For the second let \(N\) be even. By (S1), \(\ee^{-fNM}\Tr V_N^M\to z_+(\tau)=\ee^{\pi\tau/6}(1+O(\ee^{-c_0\tau}))\) for even \(M\). The argument of Lemma~\ref{top}, now with \(\sum_ip_i^2\to1+O(\ee^{-c_0\tau})\), shows that for large \(N\) the largest modulus \(\Lambda_N\) of an eigenvalue of \(V_N\) is simple. By arrow reversal it belongs to the block \(S^z=0\), so its eigenvector is \(v_0\). Moreover, for \(U=V_N/\Lambda_N\), \(\Pi\) the projection on \(v_0\), and even \(m\) with \(m/N\to\tau'\), \(\tau'\) large,
\[
 \|U^m-\Pi\|_{\HS}^2=\Tr U^{2m}-1=O(\ee^{-c_0\tau'}),\qquad \Tr U^m=1+O(\ee^{-c_0\tau'}).
\]
Let \(O=\sigma^+_0\sigma^-_r\) with \(r/N\to u\in(0,1)\), let \(l\) be even with \(l/N\to1\), and put \(W=U^lOU^l\). Then \(\langle O\rangle_N=\Tr(\Pi W)\), and
\[
 \zeta_{N,m+2l}(S)\,\Tr U^{m+2l}=\Tr(U^mW),\qquad
 \|W\|_{\HS}^2=\Tr\bigl(U^{2l}OU^{2l}O^{*}\bigr)=\zeta_{N,4l}(S')\,\Tr U^{4l}.
\]
Here \(S\) is the pair in one row, and \(S'\) consists of this pair and the pair of opposite signs \(2l\) rows further. As in Lemma~\ref{top}, \(\Tr U^{4l}=1/\max_ip_i\le1/\sum_ip_i^2\to z_+(4)^2/z_+(8)\), now with \(p_i=\lambda_i^{4l}/\Tr V_N^{4l}\). So by (S3), \(\|W\|_{\HS}\le CF_N^2\) with \(C\) independent of \(\tau'\). So
\[
 \langle O\rangle_N=\zeta_{N,m+2l}(S)\,\Tr U^{m+2l}+O(\ee^{-c_0\tau'/2}F_N^2).
\]
Divide by \(F_N^2\), let \(N\to\infty\) and use (S2) at \(s=0\), \(\varepsilon=1\), \(\tau=\tau'+2\). As \(\tau'\to\infty\), \(\cE^+_\tau(u,0)\to(2\sin\pi u)^{-\eta}\). This proves (i).

\emph{Part (ii).} At \(c=\sqrt3\), Theorem~\ref{hom} gives \(M^{1/3}F_M\to\kappa\) for odd \(M\), and Proposition~\ref{oddeven} extends this to all lengths. Insert it in (i): the limit is \(\kappa^2(2\sin\pi u)^{-2/3}=A\,(\pi/\sin\pi u)^{2/3}\) by \eqref{A}. Therefore
\[
 r^{2/3}\langle\sigma^+_0\sigma^-_r\rangle_N\longrightarrow A\left(\frac{\pi u}{\sin\pi u}\right)^{2/3}\qquad(r/N\to u),
\]
and the right side tends to \(A\) as \(u\to0\). Given \(r\to\infty\), choose even \(N=N(r)\) with \(r/N\to0\) so slowly that \(r^{2/3}\langle\sigma^+_0\sigma^-_r\rangle_{N}\to A\) still holds. By (S4) the same limit holds on the infinite chain.
\end{proof}

\section{Remarks}

\paragraph{Numerical illustration.} Table~\ref{tab} lists \(L^{1/3}F_L\) at \(\Delta=-\frac12\) for rings of both parities, from the lowest eigenvectors of \eqref{H} in double precision. The odd entries agree with \eqref{main}. The two parities approach the limit \(\kappa=0.95527\) from two sides, which is consistent with Proposition~\ref{oddeven}. The table is an illustration and is not used in any proof.

\begin{table}[ht]
\centering
\begin{tabular}{c|cccccc}
\(L\) even&4&6&8&10&12&14\\
\(L^{1/3}F_L\)&0.94005&0.94984&0.95298&0.95426&0.95486&0.95516\\[2pt]
\hline\rule{0pt}{12pt}%
\(L\) odd&5&7&9&11&13&15\\
\(L^{1/3}F_L\)&0.95759&0.95647&0.95600&0.95576&0.95562&0.95554
\end{tabular}
\caption{Scaled matrix elements \(L^{1/3}F_L\) at \(\Delta=-\frac12\). For even \(L\) the matrix element is between \(S^z=0\) and \(S^z=1\), for odd \(L\) between \(S^z=-\frac12\) and \(S^z=\frac12\). The limit is \(\kappa=0.95527\).}\label{tab}
\end{table}

\paragraph{Sign conventions.} On an even ring, conjugation by \(\sigma^z\) at every second site turns \eqref{H} into the chain with antiferromagnetic exchange in all directions and anisotropy \(+\frac12\). It multiplies \(\langle\sigma^+_0\sigma^-_r\rangle\) by \((-1)^r\). On an odd ring no such map exists, and the sign in \eqref{H} matters.

\paragraph{What is and is not proved.} Theorems~\ref{hom} and~\ref{inh} and Proposition~\ref{closed} are unconditional. Theorem~\ref{cond} is an implication. Its hypotheses fix the form of the scaling limit but not the size of \(F_N\), and the exact odd ring supplies that size. Proposition~\ref{oddeven} is not tied to \(\Delta=-\frac12\). At any other \(c\in[1,2)\) where \(F_L\) could be evaluated on rings of one parity, the same argument would give the amplitude under (S1)--(S4).

\paragraph{Use of AI.}
Anthropic's Claude developed the proofs, searched the literature and prepared the manuscript under the author's direction. Separate Claude runs checked the arguments without access to the earlier work, and exact computations tested the finite formulas. These checks are not a substitute for review by a human referee.

\end{document}